\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.14in,textheight=8.73in,centering,
  headheight=15pt,headsep=17pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks,bookmarksnumbered=true,pdfdisplaydoctitle=true]{hyperref}
\hypersetup{pdftitle={Distinct distances in planar sets with no isosceles triples},
 pdfauthor={David Avezzano},pdfsubject={Discrete geometry and formal verification},
 pdfkeywords={distinct distances, scalene triples, discrete geometry, Lean}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\footnotesize
    \textsc{Distinct distances without isosceles triples}\hfil
    \itshape\leftmark}\vskip 4pt\hrule height .35pt}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\running}[1]{\markboth{#1}{#1}}
\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ax}[1]{{\small\ttfamily #1}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\texttt{doi:#1}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\distset}{\mathcal D}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\navline}[2]{\noindent\hyperref[#1]{\textbf{\ref*{#1}}\quad
 #2\hfill\pageref*{#1}}\par}
\begin{document}
\pagestyle{paper}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Distinct distances in planar sets\\[3pt]
with no isosceles triples\par}
\vspace{8pt}
{\large David Avezzano\par}
\smallskip
{\small 21 December 2026\par}
\end{center}
\begin{abstract}
Suppose every three distinct points of a finite set in the Euclidean plane
determine three different distances, including when they are collinear.
We report a Lean proof that, for every fixed $C>0$, every sufficiently large
such set of $n$ points determines more than $Cn$ distinct distances.
This is the planar question in Erd\H{o}s problem 657. The proof combines
a geometric selection of points across scales with estimates for the
arithmetic heights of coordinates and rotations. The two arguments meet
in a count of the ways a small sample can determine pairs of points.
We explain the main reductions, the use of earlier distance lemmas and
the order of the limiting arguments. The full proof is in Lean.
\end{abstract}
\begingroup\small
\noindent\textbf{Contributions and verification.}
David Avezzano chose the research directions, supervised the work and
decided which arguments to pursue and present. AI agents developed
substantial parts of the mathematics, wrote most of the text, produced
the Lean formalization and wrote code for verification. OpenAI Codex
helped prepare this report and run the checks. The formal result and
the scope of those checks are specified in Section~\ref{sec:verification}.
No independent human review is claimed.
\par\endgroup
\medskip\hrule height .4pt
\running{The planar problem}
\section{The planar problem}\label{sec:statement}
For a finite set $P\subset\R^2$ write
\[
  \distset(P)=\{\norm{x-y}:x,y\in P,\ x\ne y\},\qquad D(P)=\abs{\distset(P)} .
\]
Call $P$ \emph{proper} if for each triple of distinct points $x,y,z\in P$
the numbers $\norm{x-y},\norm{y-z},\norm{z-x}$ are pairwise distinct.
This includes the test on a line. For example, three equally spaced
points fail it.
\begin{theorem}\label{thm:main}
There exists a function $f\colon\N\to\R$ with $f(n)\to+\infty$ such that
for every $n\in\N$ and every proper $P\subset\R^2$ of size $n$ one has
\[
                           D(P)\ \ge\ n f(n).
\]
\end{theorem}

\newpage
\running{The planar problem}
\subsection{What the quantifiers say}\label{sec:quant}
Theorem~\ref{thm:main} is equivalent to the assertion
\begin{equation}\label{eq:uniform}
 \forall C>0\quad\exists N\quad\forall P\text{ proper},\qquad
 \abs P\ge N\ \Longrightarrow\ D(P)>C\abs P .
\end{equation}
Indeed, given $f$, take $N\ge1$ so that $f(n)>C$ for all $n\ge N$.
Conversely, for order $n$ take the greatest integer $k$ between $0$ and
$n$ such that $D(P)\ge kn$ for \emph{every} proper $P$ of that order.
Zero is always available. By~\eqref{eq:uniform} each fixed positive integer
is available for all sufficiently large $n$, so these greatest integers
tend to infinity. This also defines $f$ at orders zero and one.

For a point $x\in P$, called a \emph{pin}, the map $y\mapsto\norm{x-y}$
on $P$ is injective. An equality with two different arguments would
give a forbidden triple, since only $x$ maps to zero. Conversely any
two sides of a triple share a pin, so injectivity at all pins suffices.
Thus a fixed positive length occurs on a matching, and $D(P)\ge n-1$
for $n\ge1$. The difficulty is to gain an unbounded factor over the
count at one pin.

\subsection{History and related results}\label{sec:history}
Erd\H{o}s credited the question in fixed dimension to R.~O.~Davies
and himself \cite[p.~136, (14.8)]{E73}. He gave the three-distance
formulation in \cite[p.~101]{E75} and explicitly treated a three-term
arithmetic progression as isosceles in \cite[pp.~158--159]{E79}.
We address the plane, as in \cite{Bloom,FC}. The version in arbitrary
fixed dimension is a separate question.

The minimum is often denoted by $D(n,3,3)$ \cite{FPS}. For points on
one line, Dumitrescu \cite[Theorem~1]{Dum} obtained a superlinear
lower bound. For the plane, Pham and Shen
\cite[Theorem~1.1 and Corollaries~1.2--1.3]{PS} proved
$D(n,3,3)\ge(1+c)n$ for some absolute $c>0$ and large $n$. They
also show that each pin has many partners with substantially different
sets of distances. Their fixed gain and their assertion about individual
pins are distinct conclusions. Here the coefficient in
\eqref{eq:uniform} is arbitrary. Our theorem concerns the total count.

For comparison, let $F(M)$ be the maximum size of a set in
$\{1,\ldots,M\}^2$ containing no isosceles triple. Croot, Mao, Pohoata, Sheffer and
Yip \cite[Theorem~1.4]{CMPSY} proved a subquadratic upper bound.
Korsky constructed sets of size at least a constant times $M$
\cite[Theorem~1.1]{Korsky} and subsequently obtained
$F(M)=O(M^{1.99})$ even if equally spaced collinear triples are
allowed \cite[Theorem~1.1]{KorskyPower}. These bounds depend on
the grid size. Theorem~\ref{thm:main} has no ambient grid parameter.

\newpage
\running{Strategy and scope}
\subsection{Relation to general position}\label{sec:relative}
In Erd\H{o}s problem 98 the hypotheses are that no three points are
collinear and no four are concyclic. These predicates are quite different
from properness. A nondegenerate isosceles triangle is in general
position. Conversely, take the points $2^j$, $0\le j<n$, on one
line. An equality $2^a+2^c=2^{b+1}$ with $a<c$ is impossible by
factoring out $2^a$. These points therefore form a proper set. Even a
whole proper set on a circle is possible. Use the same numbers as
angles in a sufficiently small arc, multiplying by a common positive
factor so that the arc has length less than $\pi$ on the unit circle.
Chord length is strictly increasing in the angular gap there.

Wang \cite[Theorems~1.1--1.2]{W} reports eventual nonexistence of planar
crescent configurations and a linear excess of distance classes over
the length of a suitable interval of multiplicities, under general
position. For $n\ge4$ the line and circle examples each violate
a general-position hypothesis.

There is substantial overlap in method with Wang
\cite[Sections~1.3--1.4, 3 and 19]{W}, including the choice of
algebraic coordinates, joint depths at the places of a number field
and heights of rotations. Wang studies, in particular, rotations
between the two equal sides at the apex of an isosceles triangle.
Here no such triangle is available. In Section~\ref{sec:turn} we
compare directed edges of equal length, which can have four distinct
endpoints. The formalization also reuses results on motions, projection
and concentration from work on problems 98 and 217 \cite{Ave}.
Section~\ref{sec:charts} explains what must be supplied afresh.

\subsection{How to read the argument}\label{sec:road}
Suppose there is a sequence of proper sets with only linearly many
lengths. An ordered list of distances from an unknown point to known
pins gives strong information because every pin is injective. Yet the
same limited collection of lengths must supply these lists for many
different pins. Two kinds of information are useful here.

\begin{itemize}
\setlength{\itemsep}{3pt}
\item In the Euclidean plane the proof finds a positive fraction of the points
with a bound on crowding at many scales. Narrow strips then give
triangles whose three lengths nearly determine one another.
\item In a number field realizing the same distance equalities, it
records which coordinates are close at each place. A pair may be
hard to distinguish at some places, but the product formula fixes
a total depth budget.
\end{itemize}

The sampling argument uses the first set of estimates to obtain a
large family of possible partners with restricted records in the second
description. Two incompatible conclusions then follow for a single
pair. We give details of several reductions and a guide to the more
substantial formal steps. The formal argument supplies the steps omitted from this
guide. All statements about a proof term refer to the
formalization described in Section~\ref{sec:verification}.

\newpage
\running{Stable sets and incidence}
\section{From a counterexample to stable sets}\label{sec:stability}
If~\eqref{eq:uniform} fails, after rounding the coefficient up we have
one fixed positive integer $C$ and arbitrarily large proper sets $P$
with $D(P)\le C\abs P$. We will use stability under deletions.
\begin{lemma}\label{lem:stable}
Every such $P$ has a subset $S$ with $\abs S\ge3\abs P/4$,
$D(S)\le C\abs S$, and, for every $U\subseteq S$,
\begin{equation}\label{eq:deletion}
     \abs{\distset(S)\setminus\distset(S\setminus U)}
                         \le 4 C\abs U .
\end{equation}
\end{lemma}
\begin{proof}
Maximize $4 C\abs S-D(S)$ over the subsets of $P$. The maximum
is at least $3 C\abs P$, which gives the size assertion and also
$D(S)\le 4 C\abs S-3 C\abs P\le C\abs S$. Compare the maximizing
score with that of $S\setminus U$. The difference in the two distance
counts is the left side of~\eqref{eq:deletion}, by inclusion.
\end{proof}

Call such a proper set $S$ stable. Since the distances at a pin in
$S$ are distinct, there are at most $4 C\abs U$ other sites whose
distance from that pin has disappeared entirely from $S\setminus U$.
The pin itself may have been deleted. A pin outside $S$ has no such
guarantee. Properness passes to subsets. Stability is used for the
whole set at this stage and is not assumed for subsequent subsets.

Replace each counterexample by $S$ and write $P$ again for the
result. We have a sequence with $n=\abs P\to\infty$, and may take
$n\ge3$ throughout. Unless specified otherwise, an eventual assertion
below concerns this sequence. Constants may depend on the fixed $C$.

\subsection{Why equal edges matter}\label{sec:edges}
Let $r_d$ count the ordered pairs of length $d>0$ in $P$. Writing
$E$ for the number of ordered comparisons of two positive equal
lengths, we obtain
\begin{equation}\label{eq:energy}
  \frac{n^2(n-1)^2}{D(P)}
       \le E=\sum_{d\in\distset(P)}r_d^2
       \le n^2(n-1).
\end{equation}
The lower bound is Cauchy--Schwarz. For the upper bound use $r_d\le n$,
since the first endpoint determines the second. Thus $E$ has order
$n^3$. A power saving in any restricted type of comparison will put
most comparisons outside that type.

\newpage
\running{Motion counts}
\subsection{Assignments and motions}\label{sec:incidences}
Regard $(a,c)\in P^2$ as the assignment $a\mapsto c$. Two
assignments $(a,c),(b,d)$ with $\norm{a-b}=\norm{c-d}>0$ determine
a unique isometry of each orientation realizing them. In complex
coordinates the direct one has multiplier $(d-c)/(b-a)$ and sends
$a$ to $c$. The other is obtained by conjugating the input and
adjusting the multiplier. We fix the orientation when counting.

Here is an incidence estimate used in the proof. For an assignment
list $L\subseteq P^2$ let $r_L(g)$ count the assignments realized
by $g$. If $n^{99}\le m^{100}$ and $\abs L\le m^2$, then, eventually,
\begin{equation}\label{eq:tail}
 j^2\,\#\{g:r_L(g)\ge j\}\ \le\ A m^3,\qquad j\ge2 .
\end{equation}
Here $m,j$ are integers. The formal estimate permits any finite
family of these motions, and the two-assignment observation gives
finiteness. In particular the number of comparisons realized by
motions with at most $K$ hits is $O(m^3(1+\log K))$ for $K\ge1$.
Indeed, group the hits in $[2^i,2^{i+1})$ for $i\ge1$ and multiply
the bound on each group by $2^{2i+2}$.

There are two refinements. For lists of sizes at most $m^2,M^2$
with $M\ge m$, the count with one assignment in each, and at most
$K$ hits in at least one list, is $O(mM^2(1+\log K))$. For an
arbitrary list partitioned into classes of size at most $m^2$, the
same-class count, with at most $K$ hits in the indicated class,
is $O(mn^2(1+\log K))$. Both use the same lower cutoff on $m$. For a related bipartite
distance problem see Mathialagan \cite{Math}.
The second estimate can be applied when a label is a whole string of
observations.

\para{Source of the estimates}
For the motion viewpoint see Guth and Katz
\cite[Section~2]{GK}. The proof of \ax{Density.eventual\_incidence}
first removes a common set of at most $n^{13/10}$ exceptional
assignments. The resulting
bounds on rich motions and on lines let one count the surviving
incidences. The cost of restoring the removed assignments is absorbed
at the stated list sizes. This last step matters for lists chosen
\emph{after} other data have been exposed. No general-position
assumption occurs in the resulting bound.

\newpage
\running{The progression bound}
\subsection{An arithmetic input to the motion estimates}\label{sec:interval}
One source of degeneracy in the counting of motions is a large family
of translations with many realizations. Even on one line, a set of
sites cannot include $u,u+a,u+2a$ for $a\ne0$. More generally,
the proof controls repeated compositions of motions using a quantitative
bound for progressions in integer intervals. We specify the bound since
qualitative finiteness at each density would lose the scale information
needed later.

Write $b(L)=1+\lfloor\log_2(2L)\rfloor$ for a positive integer $L$
and put $b(0)=1$. The interval input used throughout is
\begin{equation}\label{eq:interval}
 S\subseteq[0,L\abs S)\cap\N,\quad S\text{ has no nonconstant
 three-term progression}
 \quad\Longrightarrow\quad \abs S\le2^{b(L)^{152}} .
\end{equation}
For the underlying method see Kelley and Meka \cite{KM} and Bloom
and Sisask \cite{BS,BS2}. Seven modules adapt code from Kocupyr's
Lean formalization \cite{Koc}. The argument uses the exponent-nine
branch of that formalization, without the stronger exponent in its
title.

Here are two details of the reduction. Translate a nonempty set in
$[0,N)$ to $[1,N]$ and use the cyclic group of order $2N+1$.
For $a,b,c$ in this translated interval, $a+c$ and $2b$ are in
$[2,2N]$, so congruence modulo $2N+1$ implies equality. In the
density increment proof, start with deficit
$u=\log((2N+1)/\abs S)$. Unless
$\log N\le10^{40}(1+u)^9$, the regularity and size estimates for
the successive Bohr sets permit a decrease in deficit of $1/200$
per step. Nonnegativity rules out more than $200u$ such steps.
The formal input is obtained by combining the growth and iteration
lemmas \ax{regularGrowth} and \ax{regularCriterion}.

Set $N=L\abs S$. The empty case is immediate, and otherwise $L\ge1$
and $b=b(L)\ge2$. Using $2N+1\le3N$ gives
\[
 \log \abs S\le\log N\le10^{40}(3+\log L)^9
                 \le10^{40}(2b)^9\le b^{152}\log 2 .
\]
The last inequality uses $10^{40}2^9\le2^{143}\log 2$. This proves
the conversion in~\eqref{eq:interval}.

In particular the incidence argument, with this input and the assumed
distance cap, eventually bounds the population of a line through two
sites by $n/(2\lceil n^{1/100}\rceil)$. This is a derived restriction
along the counterexample sequence. It is what makes a noncollinear
choice inside a sufficiently large subset possible.

\newpage
\running{Arithmetic coordinates}
\section{A second description of the sites}\label{sec:height}
\subsection{Preserving all the distance equalities}
Index the sites, and keep the signs of three finite families of
polynomials in their real coordinates. These are differences of squared
distances, signed area determinants, and the four-point determinants
with rows $(1,x,y,x^2+y^2)$. Include repeated indices. In particular,
comparison with a zero length distinguishes distinct sites. A zero
sign must remain zero. Simply rounding the coordinates would destroy
the equalities that we want to count.

The finite specialization theorem in \ax{Specialize.algebraic\_tuple}
gives real algebraic coordinates with the same signs. In the proof one
represents a finite generating set of the original coordinates by
sequences of algebraic numbers in an auxiliary ultrapower. Polynomial
evaluation respects the representation. The sign conditions, including
exact vanishing, hold on sets belonging to the ultrafilter. Only
finitely many intersections are needed to choose a single ordinary
algebraic tuple. The distance comparison signs induce a bijection of
the attained length classes respecting every pair of indices.
Consequently injectivity, the count and~\eqref{eq:deletion} are preserved.

Now choose a number field $F\subset\C$ containing the coordinates
and $\mathrm i$, closed under conjugation. Write $z_j=x_j+\mathrm i y_j$
and $w_j=x_j-\mathrm i y_j$. The array
\begin{equation}\label{eq:labels}
              \lambda_{ij}=(z_i-z_j)(w_i-w_j)
\end{equation}
is the squared length array at the given embedding. In every other
embedding the products still obey the same algebraic equalities.
The two coordinates need no longer be complex conjugates there.

\subsection{Depth at a place}
Use absolute values $\abs{\cdot}_v$ and positive local weights $\omega_v$
normalized by the field degree as in \cite[Section~4]{Sil}, with
$\sum_v\omega_v\log\abs a_v=0$ for $a\in F^\times$.
Write $\operatorname{ht}(a)=\sum_v\omega_v\log^+\abs a_v$ for
absolute logarithmic height, taking $\operatorname{ht}(0)=0$.
For either coordinate list $u=z,w$ set
\[
 R_v(u)=\max_{i,j}\abs{u_i-u_j}_v,\quad
 H(u)=\sum_v\omega_v\log R_v(u),\qquad H=H(z)+H(w).
\]
All diameters are positive. The sums can be restricted to the
infinite places and the finite places at which some nonzero
difference fails to be a unit. The field and this finite support
are attached to the full population.

\newpage
\running{A fixed depth budget}
For $i\ne j$ put
\[
 d_v^u(i,j)=\log\frac{R_v(u)}{\abs{u_i-u_j}_v}\ge0.
\]
An exceptionally close pair has large depth. The product formula gives
a useful identity for \emph{every} pair of distinct indices,
\begin{equation}\label{eq:budget}
 \sum_v\omega_v\bigl(d_v^z(i,j)+d_v^w(i,j)\bigr)=H .
\end{equation}
In particular $H\ge0$. A common translation or a nonzero rescaling of
a coordinate leaves its depths unchanged. Conjugation gives
$H(z)=H(w)$. The construction selects a realization with $1+H$ at
most twice the infimum of $1+H$ over the algebraic models of the sign
pattern. The shift by one allows for a zero infimum of $H$ and requires
no assertion of attainment.

\subsection{Why bounded height is impossible}\label{sec:div}
The formal argument gives $H\to\infty$ along the sequence. The following
is a guide to this step. Suppose $H\le H_0$ along a subsequence.
Select a list of $m$ infinite places, with repetition, according to
their weights. Normalize both coordinates at each selected place to
diameter one. By~\eqref{eq:budget}, for a sufficiently small fixed
$\eta>0$ a given distinct pair is rarely within $\eta$ in either
coordinate. A product estimate and averaging give a list for which at
most $n^2/B^{128}$ ordered pairs are close in at least $m/64$ positions,
including the diagonal in this exceptional count. Here $B=2^m$ is
chosen on the order of a sufficiently large multiple of $1+\log n$.

For a site $x$, read its squared lengths to a fixed number of random
pins, including zero among the possible labels. At each selected place
these labels, after normalization, estimate the mean product of the two
coordinate differences. Centering the coordinates turns that mean into
the product of the centered coordinates plus a term independent of $x$.
Each pin choice is recovered from its label once $x$ is known. Counting
lists of labels and common sets of exceptional positions therefore gives
a class $U$ of at least $n/B^2$ sites with nearly equal centered products
at most positions.

At many of these positions the products are bounded away from zero.
Otherwise one of the two coordinates would be small for each site,
making at least half the ordered pairs in $U^2$ close there. Summing
over positions would violate the exceptional-pair estimate. The next
step converts the good positions into classes of assignments.

\newpage
\running{Two forms of concentration}
To see how, denote four centered pairs of coordinates by
$(a,A),(b,B'),(c,C'),(d,D')$, with
$(a-b)(A-B')=(c-d)(C'-D')$. Expanding gives
\begin{align*}
 aA(ad-bc)(ac-bd)
    &=a(a-b)cd(aA-bB')\\
    &\quad+abd(c-d)(aA-cC')-abc(c-d)(aA-dD').
\end{align*}
The right side is small, so either $a/c$ is close to $b/d$ or $ac$
is close to $bd$. The precision is fixed after $\eta$ is fixed.
For either choice, four shifted square grids suffice to put the two
nearby values into a common square for one shift. Thus at most
$8^m=B^3$ choices of partitions suffice to cover the comparisons.
For a fixed target, sources in one class are close on the good
positions. The exceptional-pair bound and Cauchy--Schwarz bound the
size of a class by $n^2/B^{64}$.

Apply the same-class estimate of Section~\ref{sec:incidences} with
$r=1+\lfloor n/B^{32}\rfloor$ in place of its integer $m$.
The scale condition holds eventually. We get at most
$O(B^3rn^2(1+\log n))$ comparisons on $U$, whereas the lower
bound in~\eqref{eq:energy} applied to $U$ gives
$\gg\abs U^4/n\ge n^3/B^8$ up to a fixed factor. The upper bound
is $o(n^3/B^8)$. This explains the contradiction in the bounded-height
argument.

\subsection{Two concentration estimates}\label{sec:joint}
Write
\[
       J(i,j)=\sum_v\omega_v\min\{d_v^z(i,j),d_v^w(i,j)\}
                    \qquad(i\ne j).
\]
Two different estimates are needed. The first concerns a \emph{pair}
which is close in both coordinates. For each fixed $\Delta>0$ there
exists $\gamma>0$ such that eventually
\begin{equation}\label{eq:joint}
           \#\{(i,j):i\ne j,\ J(i,j)\ge\Delta H\}
                          \ll n^{2-\gamma}.
\end{equation}
The second concerns \emph{two populations} which may be disjoint.
For fixed $\delta>0$ let $u_v$ be the largest positive depth at which
a ball on each axis contains at least $\delta n$ sites, or zero when
there is none. The balls are centered at sites, with possibly different
centers. A depth-$r$ ball on axis $z$ has radius $R_v(z)\ee^{-r}$
and includes its center. For all large $n$, $\delta n>1$, so each
positive maximum occurs at a pair depth. The second estimate is
\begin{equation}\label{eq:opposite}
                         \sum_v\omega_v u_v=o(H).
\end{equation}

\newpage
\running{Recovering sites}
For~\eqref{eq:joint} the argument arranges the attained depths in
layers, weighted by the place weight times the difference between
successive levels, divided by $H$. An integral of the two simultaneous
ball tests is exactly the minimum of the depths. For~\eqref{eq:opposite}
one can use just the attaining level at each place, with weight
$\omega_v u_v/H$. In particular, the latter estimate is not inferred
from pair concentration.

In both arguments one tests lists of levels, allowing repetitions.
Two large balls may have a substantial overlap. Otherwise one uses
two classes close on opposite axes and separated on the remaining
ones, at reduced depth. Distance readings to small sets of probes
and the same-class incidence estimate supply finite lists of possible
coordinate records. A repeated-pair argument forces much greater
depth on a fixed fraction of positions. The amplification must be
chosen \emph{after} that fraction is fixed. Identity~\eqref{eq:budget}
then limits the mass of the layers. These arguments are carried out
for the full set in \ax{WholeBounds.joint} and \ax{WholeBounds.opposite}.

\subsection{A uniform bound after changing origin and scale}\label{sec:sites}
A third estimate, \ax{Recovery.few}, has a different form. There is
$\varepsilon>0$ such that eventually, for every positive integer $B$
with $B^{400}\le n$ and every $a,b\in F$ with $b\ne0$,
\begin{equation}\label{eq:sites}
 B\,\#\{i: \,\operatorname{ht}((z_i-a)/b)\le\varepsilon H\}\ \le n .
\end{equation}
There is no upper bound on the heights of $a,b$. This uniformity is
crucial because the origin and scale will be the endpoints and
difference of an edge chosen later.

Here is the counting mechanism. In a fixed changed frame put
$s=\varepsilon H$, let $V$ consist of sites of height at most $s$
and $U$ of sites of height greater than $6001s$. For $x,y\in U$
count assignments $p\mapsto q$ in $V^2$ such that
$\abs{x-p}=\abs{y-q}$. Each projection of this list is injective.
Subtracting one squared-distance equation from the others cancels
the common quadratic terms in $x,y$. Three records with
noncollinear $q$'s give affine expressions for $y,\bar y$ in
$x,\bar x$. If a remaining relation determines $\bar x$ from $x$,
substitution gives a quadratic equation with controlled coefficients.
The large height of $x$ forces that polynomial to vanish identically.
This leaves a union of two isometries. The other alternative, applied
in both directions, gives affine maps between the projections.

\newpage
\running{Rotation heights}
The formal deletion estimate controls each alternative after removing
a common exceptional family of assignments. Short rows need no
elimination. A removed assignment costs at most $n$ records by pin
injectivity. Counting the same records from below by Cauchy--Schwarz
over at most $(C+1)n$ labels yields
\[
       W(\abs U\abs V)^2\le4(C+1)n^4,\qquad
                    W=2\lceil n^{1/100}\rceil .
\]
Put $g=2(4C+1)$. If $g\abs U\ge n$ this implies~\eqref{eq:sites}
for large $n$, since $B^2\le n^{1/200}=o(W)$. Otherwise
\eqref{eq:deletion} supplies, at each pin in $U$, two distinct
partners outside $U$ whose distances to the pin are also realized
by pairs outside $U$. Subtracting the two circle equations and
solving the remaining quadratic bounds every site height by $10^6s$.
The global estimate for this case is
\[
       H\le13\log 2+32g^2(\log 2+2\cdot10^6s).
\]
It uses invariance of the span height in the new frame. Since
$H\to\infty$, taking $\varepsilon=(14+32g^2\cdot2000001)^{-1}$
makes the right side smaller than $H$ eventually.

\section{A saving for rotations of small height}\label{sec:turn}
For an ordered edge $e=(a,b)$ let $z_e=b-a$ in the physical
complex plane and write $d_e=\abs{z_e}>0$. For
$T=\varepsilon H/3978$ let
\[
 E_T=\#\{(e,f):d_e=d_f,\ \operatorname{ht}(z_e/z_f)<T\}.
\]
The ratio is a unit complex number at the physical embedding. It
can have large height. The estimate needed for sampling is
\begin{equation}\label{eq:rotation}
     E_T\le2n^{3-\kappa},\qquad \kappa=1/1600
\end{equation}
eventually. The gain here concerns a restricted part of
\eqref{eq:energy}. It gives no such exponent in Theorem~\ref{thm:main}.

For each length $d$, take an edge vector $A_d$ of that length maximizing
the number of numerators with ratio height less than $T$.
Mark all corresponding numerator edges, and denote their total number
by $M_0$. There are at most $n$ possible denominators at a given
length. Hence $E_T\le n M_0$. Ordered pairs of marked edges with a
common origin number at least $M_0^2/n$, by squaring the outdegrees.

\newpage
\running{Five common lengths}
\subsection{Why five common closing lengths are too many}\label{sec:five}
Take marked edges $(a,b),(a,x)$ of lengths $d,e$. Write
\[
  w=\frac{x-a}{b-a}=u\,\frac{A_e}{A_d},\qquad
       u\bar u=1,\quad \operatorname{ht}(u)\le2T .
\]
Call this pair high if $\operatorname{ht}(w)>3978T$. For fixed $d$
list, for each $e$, the possible closing lengths $\abs{x-b}$ of high
pairs. No list contains zero. We show that the lists for different
$e,f$ have at most four common entries.

Set $A=A_e/A_d$, $B'=\bar A$, $C'=A_f/A_d$, $D'=\overline{C'}$ and
$U=2T$. In particular $AB'\ne C'D'$. At a shared closing length,
choose phases $u,v$ from the two lists. Equality of the squared closing
lengths divided by $d^2$ reads
\[
        AB'-uA-u^{-1}B'=C'D'-vC'-v^{-1}D' .
\]
Suppose there are five such readings. Both the $u$'s and the $v$'s
are separately distinct, since each phase determines the closing
length on its own side. Interpolate the values $uv$ and $v/u$ at
the same three nodes $v$ by quadratics $P,Q$ of degree at most two.
The preceding identity multiplied by $v$ yields
\begin{equation}\label{eq:interp}
        AP(X)+B'Q(X)=D'+(AB'-C'D')X+C'X^2 .
\end{equation}
Indeed both sides agree at three nodes. If $Q(v)=v/u$ on all five,
then also $P(v)=uv$ there, whence $PQ=X^2$ by degree. Both polynomials
must be monomials. Degrees $1,1$ would make $u$ constant, and degrees
$0,2$ or $2,0$ would give zero linear coefficient
in~\eqref{eq:interp}. Thus some reading gives
\[
                 \frac{B'}{A}=\frac{P(v)-uv}{v/u-Q(v)} .
\]

The formal height estimates use $\log 2\le U$, which
holds eventually. Heights of first and second divided differences are
bounded by $8U$ and $20U$. Newton interpolation bounds the coefficients
by $64U$, and evaluation costs at most $197U$. Thus the last quotient
has height at most $400U$. Comparing coefficients
in~\eqref{eq:interp} gives at most $529U$ for the heights of $C'/A$,
$D'/A$ and $(AB'-C'D')/A$. Use
\[
             A=\frac{(AB'-C'D')/A}{B'/A-(C'/A)(D'/A)}
\]
to get $\operatorname{ht}(A)\le1988U$ and hence
$\operatorname{ht}(w)\le1989U=3978T$, a contradiction.

\newpage
\running{Counting congruent copies}
\subsection{Counting the marked pairs}\label{sec:counts}
Put $q=D(P)$. At fixed $d$, let $m_\ell$ be the number of lists
containing $\ell$. Counting intersections of lists gives
\[
  \sum_\ell m_\ell^2\le q^2+4q(q-1)\le5q^2 .
\]
By Cauchy--Schwarz and summation over $d$ there are at most
$\sqrt{5q^5}$ ordered length triples. Given three lengths, $w$ is
determined up to conjugation by its distances to $0$ and $1$.
This remains true when the three sites are collinear.

To pass from shapes to actual triples, call $(a,b,x)$ with $a\ne b$
a face, determined up to direct congruence by $d,w$. Let $r(s)$ be
the number of copies of a face $s$. Adjoin a fourth site $y$ to form
a flag, also counted up to direct congruence. For a point $z$ anywhere
in the plane let $\nu(z)$ count sites whose distance from $z$ belongs
to $\distset(P)\cup\{0\}$.

\para{The geometric estimates}
Take $m=\lceil n^{1/3}\rceil$ and $B=\lceil n^{1/800}\rceil$. For
finite sets of locations with $\nu(z)\ge2$, the proof obtains
\[
       \sum_z\nu(z)^3\le M n^4m,\qquad
       \sum_z\nu(z)^4\le M n^5 .
\]
For example, with $N=n(q+1)$, the bound for $u$ locations each
having at least $j\ge2$ viewers is
$uj^3\le 8N(n+1)j^2+27648N^2$.
In the crossing argument for this bound, take disjoint chords along
each of the two branches of a circle in a generic projection.
A repeated chord can be charged to another center sharing it.
Subtracting the circle equations shows that all chords shared with
that center are parallel. On a single branch the disjoint chords have
strictly ordered slopes. This bounds the charges without a hypothesis
on the number of concyclic sites. At high degrees a fourth-moment
tail takes over.

For a flag $p$, align its copies with $p$ by direct isometries and
let $V_p$ be the union of the images of the full set. The expansion
estimate gives $r(p)n^2\le2Z\abs{V_p}^2$. The constants $M,Z$ may
grow with $n$. The quantitative estimates used here give, eventually,
\begin{equation}\label{eq:cost}
               80(C+1)^5 Z^2B^8M^6m^2\le n .
\end{equation}
In particular, polylogarithmic factors in the moment bounds are
retained when checking this inequality.

\newpage
\running{From edges to description}
Each location in $V_p$ sees every entry of $p$. Summing over actual
flags therefore gives $\sum_p\abs{V_p}\le Mn^5$. Put
$R=2Z(BM)^2$ and $H_*=BMmR$. At most $n^4/B$ flags have $r(p)\ge R$.
For every other flag, send its face to each congruent face and record
the image of its fourth entry. Given the target face and the recorded
image, all compatible source flags are congruent. Hence the number
of sources is at most $R$. The third moment bounds the number of
such records with sources by $RMn^4m$. At most $n^4/B$ of these
lighter flags can thus have $r(s)\ge H_*$ for their face $s$.
Each face has $n$ extensions. We obtain
\[
                 B\,\#\{s:r(s)\ge H_*\}\le 2n^3 .
\]
The remaining high pairs number at most
$2H_*\sqrt{5q^5}\le n^3/B$ by~\eqref{eq:cost}. For low pairs,
apply~\eqref{eq:sites} separately at every ordered base, using
$w=(x-a)/(b-a)$. This contributes at most $n^3/B$, including pairs
using the very same marked edge twice. The choice of $B$ is admissible
since $B^{800}\le2^{800}n\le n^2$ for $n\ge2^{800}$. Consequently
\[
         M_0^2/n\le4n^3/B,\qquad B E_T^2\le4n^6 .
\]
This gives~\eqref{eq:rotation}.

\subsection{A consequence for linear combinations}\label{sec:linear}
Fix $k$. Suppose $s$ sites are linear combinations of the same $k$
field elements with coefficient heights at most $V=eH$.
For sufficiently small fixed $e>0$, there is a power saving on $s$,
uniformly in the generators. Here is the reduction.

An auxiliary packing lemma concerns nonzero elements $x$ of a single
length class, so $x\bar x$ is constant. If the $x$ have descriptions
at cost $V$ and pairwise ratio heights greater than $D_kV$, at most
$2^k$ are possible. The proof eliminates one generator at a time.
Either a subfamily has a shorter description, or $k$ selected rows
describe the whole family at a controlled cost. In the second case
the local triangle inequality bounds the norm at each place by a
multiple of the largest selected norm. Apply this both to $x$ and to
$\bar x$. On $2^k+1$ separated rows, two sets of more than half
the rows intersect. The common product then bounds the ratio height
after summation over places.

\newpage
\running{Selection in the plane}
Apply packing to the ordered displacements, whose coefficient heights
are at most $3V$ by subtraction for $V\ge\log 2$. In each length
class take a maximal family separated at $3D_k V$ in ratio height.
Send each displacement to one of the at most $2^k$ representatives
within this threshold. Two displacements with the same representative
have ratio height at most $6D_k V$. Choose $e>0$ so small that this
is less than $T$. Cauchy--Schwarz now gives
\[
        [s(s-1)]^2\le q\,2^k E_T.
\]
Since $q\le Cn$, we get $s\le n^{1-\kappa/8}$ eventually. In the
formal application the choice of $e$ is simultaneous for description
lengths up to $k$ and precedes the choice of generators.

\section{Selecting a part of the plane}\label{sec:charts}
We return to the ordinary Euclidean metric. A useful feature of the
geometric selection is that it requires only properness, growth of
the order and the linear distance bound. The arithmetic estimates on
the full set are then available on the same sequence of indices.

\subsection{Correlation at shrinking radii}
The selection theorem \ax{Astra657Geometry.denseCharts} gives indices
tending to infinity, subsets $W\subseteq P$ of size $m\ge n/A$ eventually,
and fixed $A,K>0$. These choices precede any choice of a fixed
parameter $0<t\le1/3000000$. Put
\begin{equation}\label{eq:scales}
             z=n^{t/8},\qquad h=z^{-512}=n^{-64t}.
\end{equation}
Here $z$ is a scale, distinct from a site coordinate $z_i$. Eventually
there is a similarity taking $W$ into the unit disk such that, for
every $h^2\le r\le1$, the number $N(r)$ of ordered pairs of images
at distance at most $r$, including the diagonal, satisfies
\begin{equation}\label{eq:chart}
                   N(r)\le K m^2 r^{7/4}.
\end{equation}
The similarity and the starting index may depend on $t$. The number
field, its places and $H$ are those of $P$ before the similarity.

The proof seeks a positive fraction of sites for which rescaling
prevents concentration in small clusters or near a line. It organizes clusters by containment at successive scales.
For large subsets, the line bound from Section~\ref{sec:interval}
allows a sample of nine sites with no three collinear. Greedily
avoid the finitely many lines spanned by earlier choices. This is
the source of the positive-area triples used to measure width.

\newpage
\running{Strips and nearly flat triangles}
\para{Which geometric estimates carry over}
The selection and projection arguments use the earlier spatial
selection, row energy and ordered projection estimates. The projection argument draws on
the gap method of Guth, Katz and Zahl \cite[Sections~4--6]{GKZ}. A site of $P$ sees at most one
other site at a given distance. An external center can see many. The new comparison estimates handle the
latter case without importing a bound for four concyclic points.
The projection step gives, above a fixed threshold and for
$X^{10000000}\le m$,
\[
              X^{1750} N(X^{-1000})\le m^2 .
\]
Substitute $X=r^{-1/1000}$. The size test holds eventually because
$r^{-10000}\le n^{1280000t}\le\sqrt n\le m$. Below the fixed
threshold use $N(r)\le m^2$ and enlarge $K$. This gives exactly the
exponent in~\eqref{eq:chart}.

\subsection{Why strips give repeated triangles}\label{sec:flat}
A triple of points separated by at least $b>0$ in a strip of
half-width $2h$ has one length within $48h^2/b$ of the sum of the
other two. Equivalently, a specified length is that close to either
their sum or their absolute difference. To see the quadratic error,
project onto the midline. A length $\ell\ge b$ projects to a length
$p$ with
\[
               0\le\ell-p=\frac{\ell^2-p^2}{\ell+p}
                        \le \frac{16h^2}{b}.
\]
The projected lengths satisfy an exact relation. Add the three errors.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(330,74)
\thinlines
\put(12,10){\line(1,0){274}}
\put(12,62){\line(1,0){274}}
\multiput(12,36)(8,0){34}{\line(1,0){4}}
\multiput(35,23)(0,3){5}{\line(0,1){1.4}}
\multiput(136,36)(0,3){6}{\line(0,1){1.4}}
\multiput(261,27)(0,3){4}{\line(0,1){1.4}}
\thicklines
\qbezier(35,23)(85.5,38)(136,53)
\qbezier(136,53)(198.5,40)(261,27)
\qbezier(35,23)(148,25)(261,27)
\put(35,23){\circle*{4}}\put(136,53){\circle*{4}}\put(261,27){\circle*{4}}
\put(23,16){$a$}\put(133,64){$x$}\put(267,20){$b'$}
\thinlines
\put(295,36){\vector(0,1){26}}\put(295,36){\vector(0,-1){26}}
\put(300,33){$4h$}
\end{picture}\par
{\small The three projected gaps are additive in their order on the line.}
\end{center}
For fixed $q_0>0$ the formal averaging argument gives a family
$\mathcal T$ of $O(hn^3)$ ordered triples, with at least
$c h n^3$ inside every subset of $W$ of size at least $q_0 n/4$.
The number of direct congruence types in the family is
$O(h^2n^3)$. The factor of $h$ between the two counts forces
repetition. The next estimates explain the uniformity required of
this family.

\newpage
\running{Two controls on repetitions}
For the lower count the proof averages occupancies of projections
over a finite grid of slopes and offsets, capping both a fine and a
wider window. The fine cap controls triples with a short edge.
For example, a dyadic summation of~\eqref{eq:chart}, weakened to
exponent $3/2$ in the maximum norm, gives
\[
 \sum_{\substack{x,y\in W\\ s_{xy}\le r}}
       \frac1{\max\{h,s_{xy}\}}\ll n^2\sqrt r,
 \qquad h\le r\le 2,
\]
where $s_{xy}$ is the maximum norm of the difference in the chosen
frame. Choose $b$ small after the fine cap, then choose the wider
cap. This order allows the close-pair loss to be made small.

The earlier Fourier estimate for distances bounds the number of
ordered pairs in a length window of radius $r\ge h^2$ by $O(m^2r)$.
Delete first edges whose surrounding window of radius $96h^2/b$
contains more than $d_0nh^2$ lengths of the full rescaled set.
Summing the window bound over the possible central lengths shows
that only $O(n^2/d_0)$ first edges are lost. For the others, any
two prescribed remaining lengths leave at most two windows for the
first length. If a window contains a surviving length, the whole
window lies in its surrounding one. Three lengths give at most two
direct types, including when the roots coincide. This proves the
type count for fixed sufficiently large $d_0$.

\para{Small subsets}
For any fixed error $\epsilon>0$ the construction also gives
$\delta>0$ so that, eventually, for all nonnegative weights $\mu(U)$
on subsets of size at most $\delta n$,
\[
  \left(\forall x\ne y,\ \sum_{U\supseteq\{x,y\}}\mu(U)\le96\right)
  \ \Longrightarrow\
  \sum_U\mu(U)\,\abs{\mathcal T\cap U^3}\le\epsilon h n^3 .
\]
This controls a family of comparison lists with bounded reuse of
pairs. The proof compares two projection widths and charges a
diagonal term only inside sets large enough to support it.

\para{Fourth sites}
The proof discards at most $q_0n/8$ sites and $q_0n^2/2$ directed
pairs for a second test. An admitted fourth location must be seen by
at least $h^{-3}$ sites of the full set, and its three radii must
come from surviving pairs. There is also a restriction on endpoints
on any one circle. We spell it out because there is no bound here on
the number of sites on an arbitrary circle.

\newpage
\running{A finite sampling experiment}
For any retained center and any group of at least $z^8$ admitted
locations on a fixed circle about that center, some two distinct
locations in the group must have fewer than $z^8$ equidistant centers
in $W$. For every incidence relation satisfying this test and the
preceding restrictions, attach to each tested triple $s$ a finite
set $L_s$ of locations incident with all three centers. The strip
estimate is
\begin{equation}\label{eq:strips}
                z^{280}\sum_s\abs{L_s}\le B_0 n^4 .
\end{equation}
The constant $B_0$ can depend on $q_0,K,C,t$. The proof draws
arcs with restricted endpoints, estimates a second moment of the
number of nearby centers at a location and applies a discrete strip
count at mesh comparable to $h$. The deleted sets are chosen before
the incidence relation and the location lists. A bound only for
one preassigned list would not suffice.

\section{Sampling with an unknown partner}\label{sec:sampling}
Choose $t>0$ with $t\le1/3000000$ and $192t<\kappa$. This is possible
after~\eqref{eq:rotation}. In particular
\[
                     h^{-3} E_T=O(n^{3+192t-\kappa})=o(n^3).
\]
This is the cost of comparisons of small height in the sampling
argument. Comparisons of larger height are controlled separately
using~\eqref{eq:opposite} and the small-subset estimate.

\subsection{What a draw records}
For a distinct pair $a,y$ and a place $v$ put
$D_v=d_v^z(a,y)-d_v^w(a,y)$. A signed level consists of a place, a positive
depth $u$ and a choice of axis. Its mass is given by
$\omega_v\dd u/H$ on each axis. For the first axis keep
$0<u\le\max(D_v,0)$, and for the second keep
$0<u\le\max(-D_v,0)$. The total mass of this region is
\begin{equation}\label{eq:signed}
    \sum_v\omega_v\abs{D_v}/H=1-2J(a,y)/H .
\end{equation}
The intervals start at zero. This choice records the difference of
the depths on the appropriate axis. The equality follows from
\eqref{eq:budget} and $\abs{r-s}=r+s-2\min(r,s)$.
Only finitely many cuts are used in the formal proof. The notation
$\dd u$ amounts to summing interval lengths between consecutive cuts.

\newpage
\running{Conditioning and prediction}
At a finite place use the partition into balls at the indicated
depth. At an infinite place use a grid of small squares with one
of finitely many offsets. The offsets are part of the unsigned
observation. Qualifying means that the two sites occupy the same
cell on the indicated axis. A block through $a$ consists of sites
in its cell at every draw made so far.

\para{Avoiding short lists}
Take $m=\lfloor(t/8)\log_2 n\rfloor$ draws. For a given sequence
of draws, list the block through $a$ if its size is strictly less
than $n^{t/16}$ and otherwise use the empty list. For each fixed
$\epsilon>0$, outside $o(n^2)$ ordered chart pairs one may remove
mass at most $\epsilon$ from the signed region in~\eqref{eq:signed}
so that the product mass of sequences listing $y$ is at most
$n^{-t/8}$. This is a statement before normalization of the
remaining weights, and the removal can depend on the pair.

The geometric argument behind this estimate starts from a hypothetical
dense set of failures. Repeated direct types give transformations
taking one triple to another. Transporting a candidate partner by
such a transformation makes its image a candidate fourth location.
The height controls allow a loss of signed levels. The failed test
would have to survive every allowed removal, including this one.
The location count is then limited by~\eqref{eq:strips}. The proof
also uses an expansion bound for images of the full set. In one form,
if each of at most $n^3$ direct motions carries at least $cn/2$
sites into the same set $U$ of at most $n^4$ locations, then their
number is at most $z^{16}\abs U^2/n^2$, eventually for fixed $c>0$.

\para{Two probability bounds}
Choose a uniform retained ordered pair and, conditional on that pair,
make independent draws using its retained qualifying weights divided
by their sum. By~\eqref{eq:joint},~\eqref{eq:signed}, the short-list
estimate and the grid error bounds, the retained mass can be taken
uniformly close to one on surviving pairs. The tolerances tend to
zero by a diagonal choice, imposing any fixed finite collection of
tests eventually.

If each hidden state has total mass at least $\rho>0$ and contributes
weight at most $\mu$ to an atom, then its conditional probability for
the next draw is at most $\mu/\rho$. Averaging with the actual
posterior preserves this bound. To compare an entire
prefix of length $i$ with unnormalized reference weights one must pay
$\rho^{-i}$ as well as the change of prior.

\newpage
\running{The selected partners}
For example, give two states equal priors and unnormalized rows
$(1,1,0)/3$ and $(1,1,1)/3$. After observing the first symbol their
posterior weights are $3/5,2/5$. The chance of that symbol on the
next draw is $13/30$, strictly larger than the $5/12$ obtained by
using the original priors again. The one-draw upper bound is $1/2$.
This elementary example illustrates the distinction between
\ax{conditional\_next} and \ax{prefix\_domination}.

\para{Predicting the axis}
For a fixed anchor and an unsigned draw, predict the axis retaining
the larger cell of the current block, breaking ties deterministically.
A very small retained cell consumes a definite part of the logarithmic
size of the block. When both cells are large, an incorrect prediction
is charged by the conditional estimate. The proof bounds the combined
cost and counts the resulting sign sequences.

For a fixed unsigned history and anchor, the error positions determine
the entire sign history recursively. For $0<r\le1$ the number of
histories with at most $b$ errors in $i$ draws is bounded by
\[
              \sum_{j=0}^{\min(b,i)}\binom ij
                       \le r^{-b}(1+r)^i.
\]
Indeed $r^j\ge r^b$ for every summand. This count, with the
whole-prefix estimate, controls the number of distance labels
remaining in the block. The reference count for a partner of a given
anchor in a block $J$ has denominator $\abs J-1$, since the anchor
is excluded.

\subsection{The output of selection}\label{sec:records}
The result is a sequence of anchors $a$ and partner sets $S\subseteq W$,
$a\notin S$, of size $N$ satisfying, for every fixed $x>0$, eventually
\[
          N\ge n^{t/16-x},\qquad D(S)\le N^{1+x}.
\]
For each fixed test index $j$, a collection of levels of bounded
total mass gives each $y\in S$ a binary record
\[
             (v,u)\ \longmapsto\ {\bf1}_{\{d_v^z(a,y)\ge u\}} .
\]
A ball of a fixed positive radius $\beta_j$ in weighted Hamming
distance contains at most $1+n^{d_j}$ partners, where $d_j\to0$.
The distance here is the sum of the weights at positions where the
bits differ. The bounds are simultaneous on the selected sets,
with the range of tested indices tending to infinity.

\newpage
\running{Motions on the selected set}
\section{Closing the contradiction}\label{sec:end}
\subsection{Motion estimates after selection}\label{sec:motion}
The original set had a linear distance bound with a fixed constant.
For the selected partners we know only $D(S)\le N^{1+o(1)}$.
In particular a theorem with an unspecified dependence on the
original $C$ cannot simply be applied again. The small record balls
of Section~\ref{sec:records} supply the additional information.

Call a positive sequence $F$ \emph{subpolynomial} in $N$ if for
every fixed positive integer $l$ one eventually has $F^l\le N$.
The proof first controls subsets with few distinct differences relative
to their size. A small collection of difference labels would identify
many binary records up to small weighted error. This is incompatible
with the record bounds on a sufficiently large subset. For at least three points on a circle, write $p_x=c+a u_x$ with
$\abs{u_x}=1$ and $a\ne0$. Use
\[
   \frac{p_x-p_z}{\overline{p_x-p_z}}
                 =-u_xu_z\,\frac a{\bar a}\qquad(x\ne z).
\]
Dividing two such identities with the same third point recovers
$u_x/u_y$. Thus the quotient belongs to the original number field
even when the displayed circle parameters have not been put in that
field.

A large family of motions with many common hits is reduced to a
subfamily $A$ with controlled $\abs{A^{-1}A}/\abs A$ and small union
of images. Holding the multiplier fixed leads to the difference
estimate. Holding a preimage fixed and using a second distinct
target leads to the circular estimate. Their combination bounds
rich motions and supplies the needed incidence estimates on $S$.

\para{Uniformity at the required scales}
For the particular sequence already selected, the proof gives a
subpolynomial lower cutoff $b_N$ and an integer $v>0$. Eventually,
for every integer $B\ge b_N$ with $B^v\le N$, one has incidence
estimates with a scale parameter $W_0\ge2B^{32}$ and additive error
$D_0\le N^3/B^{96}$. For example, the single-list bound for
$\abs L\le m^2$, $2N\le W_0m$, is
$O(m\abs L(1+\log K))+D_0$ at hit cutoff $K\ge1$.
The passage to a fixed $v$ is by contradiction. Failures arbitrarily
late for each exponent would give, on a strictly increasing subsequence,
failing choices with $B^j\le N$ for $j\to\infty$. Elsewhere use
$b_N$. This is a subpolynomial sequence, contrary to the preceding
motion estimate. The exponent depends on the selected sequence.

\newpage
\running{A list of places}
\subsection{One list and two incompatible requirements}\label{sec:list}
We describe the last two uses of sampling separately. Let
$\ell=\lceil\log N\rceil$. A second selection gives a list of $\ell$
place-depth pairs $(v_i,r_i)$ with repetitions allowed. The list has
both a separation property and enough concentrations to construct two
large subsets of $S$.

\para{Separation}
For every fixed $\tau>0$ there is a fixed $K>0$ such that, eventually,
no distinct pair of partners reaches depth $Kr_i$ on even one of the
two axes at $\tau\ell$ or more positions. The assertion is available
in the local coordinates admitted at each position. Passing to these
coordinates costs a controlled change in the depth threshold.

The scale of this assertion follows from~\eqref{eq:budget}. For a
fixed distinct pair, the mass where the sum of its depths is at least
$K$ times the level is at most $1/K$, by integrating the level
variable. Restricting to mass at least $c>0$ makes the one-draw
probability at most $1/(cK)$. For independent draws the cost of a
violation by any pair is at most
\[
                    N^2\,2^\ell(cK)^{-\tau\ell}.
\]
This is less than one for large fixed $K$. The proof uses simultaneous
tests at a sequence of thresholds so that the list is available
before the required fraction of positions is known.

\para{Two separated subsets}
The record bounds include a positive mass of levels with two substantial
concentrations. They also control the average frequency of pairs close
on both axes in very large subsets of the sample. Together with the
motion bounds, these tests lead to fixed $a,\rho>0$. For any required
large integer threshold $u$, sufficiently late in the sequence one
can choose an integer $\beta\ge u$, $\beta^u\le N$, and subsets
$U,V\subseteq S$ with $\beta\abs U,\beta\abs V\ge N$. At a common
set of at least $\rho\ell$ positions, write $t_i=a r_i$. In suitable
local coordinates the following hold.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Within either subset, differences in both coordinates have
absolute value at most $\exp(-2t_i)$.
\item Across the two subsets each coordinate difference has absolute
value greater than $\exp(-t_i/80)$.
\item Pairs of equal Euclidean length in $U\cup V$ have equal
products of coordinate differences at the position in question.
\end{itemize}

\newpage
\running{Amplifying depth}
\para{Obtaining one rectangle}
Here a rectangle means $U\times V$. To explain the selection, the
proof groups sites by their readings from a bounded number of probes
and replaces approximate product equalities by exact equalities in
a finite table. This use of exact tables is uniform in the underlying
field. Fix an ultrafilter on the indices containing every tail.
For depths $s_i>0$, take sequences with $\abs{x_i}_i\le\exp(d s_i)$
for every fixed $d>0$, modulo those with $\abs{x_i}_i\le\exp(-d s_i)$
for some fixed $d>0$. Each bound is required on a set in the
ultrafilter. The triangle inequality costs $o(s_i)$ on the log scale.
For a nonzero class, $\abs{x_i}_i>\exp(-d s_i)$ holds in the
ultrafilter for every $d>0$, so pointwise reciprocals where defined
give an inverse. Each fixed prime survives by the selection of levels.
Thus the quotient is a field of characteristic zero.

At a given position count the occupied table entries on the two sides
separately. If two entries give substantially different distributions
of products against one of the sides, those profiles separate them.
In the balanced case the products lead to a translated level set of
$XY$. On nonzero levels a product of differences determines a ratio
up to inversion. On the zero level one must distinguish the axes
and their intersection. The proof selects one class and a common
set of positions retaining a positive proportion of separated pairs
while decreasing the number of occupied entries. This finite descent
uses the actual cross separations, since distinct table entries alone
would not certify the required lower bound. Its bounded initial
number of entries is fixed before the final depth multiplier.

\subsection{The pair forced by refinement}\label{sec:amplify}
Fix the motion exponent $v$, then $a,\rho$ as above. Take $K$ from
the separation property at $\tau=\rho/2$. The formal result
\ax{Depth.deep\_pair} supplies $u$ and $\delta>0$ for these values.
Select a sufficiently late rectangle with this $u$. The local loss
$g_i$ in the logarithmic triangle inequality is zero at finite places
and $\log2$ at infinite places. On the retained positions we can
require $g_i\le\delta r_i$.

Here is the algebra behind the refinement. At one position abbreviate
$t_i$ to $t$. For a cross displacement $v'=(v_0,v_1)$ put
$Q(h)=h_0h_1$ and $L(h)=v_1 h_0+v_0 h_1$. Any other cross
displacement $h$ satisfies
\begin{equation}\label{eq:project}
                 Q(h)=L(h)-Q(v')+Q(h-v').
\end{equation}
The last term has depth at least $4t-2g_i$, because each coordinate
of $h-v'$ is a difference of two internal displacements.
Equal-length cross edges therefore give nearly equal projections.
The recording estimate for oriented differences yields a large
subset on one side with internal projections of depth at least
$4t-(3+C_1)g_i$, with a fixed cost $C_1$.

\newpage
\running{The final pair}
For two internal edges $h,h'$ of equal length in that subset, use
$Q(h)=Q(h')$ again. For $d=0,1$, cancellation gives
\[
 v_{1-d}(h_d-h'_d)(h_d+h'_d)
                  =h_d L(h)-h'_d L(h').
\]
The right side has depth at least $6t-(4+C_1)g_i$.
Choose the gap allowance so that $(4+C_1)g_i\le t/4$.
The first factor on the left has depth less than $t/80$ by cross
separation. Since $6-1/4>1/80+2(11/4)$, at least one of
$h_d-h'_d,h_d+h'_d$ has depth at least $11t/4$, with zero counted
as near at every depth. The sign may vary with the comparison,
position and coordinate. In particular we have made no division by
two at places above two.

The signed difference estimate applied successively on the two axes
leaves internal depth at least $5t/2$ after the additional fixed
losses are paid. Apply the step on both sides. This increases the
parameter $a$ by the factor $5/4$, and the cross separation survives.
For each fixed number $j$ of steps, and each sufficiently large fixed
integer $T_0$, the proof controls the total loss by a factor
$\lfloor N^{1/T_0}\rfloor$ on each side and at most $\ell/T_0$
omitted positions. These costs are part of the refinement theorem.

Choose $j$ with $2(5/4)^j a\ge K$ and $T_0\ge4$ with
$1/T_0\le\rho/2$. The base threshold can be taken at least four.
Since $\beta^u\le N$, the remaining first subset has at least
$N/(\beta\lfloor N^{1/T_0}\rfloor)\ge\sqrt N$ members. There are
therefore two distinct partners whose differences on \emph{both}
axes are near at depth $Kr_i$ on at least $\rho\ell/2$ common
positions. This contradicts Section~\ref{sec:list}.

\para{Order of choices}
The sequence of stable populations comes first. The edge saving
allows a fixed $t$, the geometric selection supplies a positive
fraction of sites, and the experiment fixes a sequence of partner
sets with its tests. The motion exponent is obtained for that
sequence. The same exponent is used to select a rectangle and to
apply the depth theorem. In particular no bound uniform over all
possible partner sequences is needed. In Lean this closes the
contradiction to failure of~\eqref{eq:uniform}, and the equivalence
in Section~\ref{sec:quant} gives Theorem~\ref{thm:main}.

\newpage
\running{The formal proof}
\section{The formal proof and its scope}\label{sec:verification}
The last file in the dependency order is
\ax{LeanProofs.Astra657Integration.Planar}.
Its theorem \ax{Astra657Integration.erdos\_657} has no parameters.
The type expands the geometry in Theorem~\ref{thm:main} using
\ax{EuclideanSpace} over the reals indexed by \ax{Fin 2}.
All three memberships, all three distinctness conditions and the
negation of the disjunction of the three distance equalities are
explicit. The image of the off-diagonal counts positive lengths once
each, although the input pairs are ordered. A separate statement
built from the definitions in \cite{FC} is definitionally equivalent
to the formal target. The exported theorem applies to it directly.

\medskip
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Mathematical step & Files within the proof library\\
\midrule
Quantifiers and deletions & \ax{Target}, \ax{Stable}\\
Integer interval and motion bounds & \ax{Rate}, \ax{IncidenceRate}\\
Realization and heights & \ax{PlaneSigns}, \ax{NearMinimum}\\
Depth estimates on the full set & \ax{WholeBounds}, \ax{Recovery}\\
Comparison and interpolation & \ax{FiveClosures}, \ax{EdgeLinear}\\
Euclidean selection and strips & \ax{Selection}, \ax{ChartsFlat}\\
Sampling and prediction & \ax{Kernel}, \ax{ExperimentLimit}\\
Motions on the selected set & \ax{Path}, \ax{SampleMarket}\\
Refinement and contradiction & \ax{DeepPair}, \ax{NoPath}, \ax{Planar}\\
\bottomrule
\end{tabular*}

\medskip
The proof uses Lean 4.36.0-rc2 and Mathlib \cite{Lean,Mathlib}.
The explicit axioms reported for the theorem are \ax{propext},
\ax{Classical.choice} and \ax{Quot.sound}. An export rooted at
this theorem was accepted by \ax{leanchecker},
\ax{leanchecker-paranoid} and Nanoda \cite{Nanoda}.
The first two use the Lean kernel. The third uses a separate checker
implementation. The proof terms and their dependencies are the
objects of these checks. This article is a guide to the proof. It omits detailed arguments
for several estimates, and the checkers do not verify the prose.

The separate source supplement includes the transitive project imports,
dependency revisions and reproduction instructions. For a short reading
route start at \ax{Planar}, then trace \ax{NoPath} backwards. The
last contradiction has two inputs, the estimates for motions of the
sample and the refinement theorem. The earlier results on the full
set produce the sample to which both apply.

\newpage
\running{Acknowledgments}
\section*{Acknowledgments}
The approach to concentration on lines, the use of trees of scales
and translations, and the three-anchor argument draw on ideas in
\cite{Pinned}, also identified in \cite[reference 30]{W}.
I thank Yuda Chen for his assistance with the earlier work on planar distances.
The interval argument uses an adaptation of Romain Kocupyr's
formalization \cite{Koc}. The authors of Formal Conjectures
\cite{FC} supplied the public statement and definitions used for the
comparison.


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\running{References}
\setlength{\itemsep}{6pt plus 1pt minus 1pt}

\bibitem{Ave}
D.~Avezzano. \emph{Distinct distances determined by planar sets in
general position}. \href{https://hexagonmath.org/2612.05244v1}{Hexagon 2612.05244v1}, 21 December 2026.

\bibitem{Bloom}
T.~F.~Bloom. \href{https://www.erdosproblems.com/657}{Erd\H{o}s
problem 657}. \emph{Erd\H{o}s Problems}, accessed 20 December 2026.

\bibitem{BS}
T.~F.~Bloom and O.~Sisask. The Kelley--Meka bounds for sets free
of three-term arithmetic progressions. \arx{2302.07211} (2023,
revised 2025).

\bibitem{BS2}
T.~F.~Bloom and O.~Sisask. An improvement to the Kelley--Meka bounds
on three-term arithmetic progressions. \arx{2309.02353} (2023).

\bibitem{CMPSY}
E.~Croot, J.~Mao, C.~Pohoata, A.~Sheffer and C.~H.~Yip.
A combinatorial large sieve for Sidon sets, distances, and norm forms.
\arx{2606.17487v2} (2026).

\bibitem{Dum}
A.~Dumitrescu.
\href{https://doi.org/10.1016/j.disc.2007.11.046}{On distinct distances
and $\lambda$-free point sets}. \emph{Discrete Math.} \textbf{308}
(2008), 6533--6538. \doi{10.1016/j.disc.2007.11.046}.

\bibitem{E73}
P.~Erd\H{o}s.
\href{https://users.renyi.hu/~p_erdos/1973-21.pdf#page=20}{Problems
and results on combinatorial number theory}. In \emph{A Survey of
Combinatorial Theory}, North-Holland, 1973, 117--138.

\bibitem{E75}
P.~Erd\H{o}s.
\href{https://users.renyi.hu/~p_erdos/1975-25.pdf#page=3}{On some
problems of elementary and combinatorial geometry}.
\emph{Ann. Mat. Pura Appl.} (4) \textbf{103} (1975), 99--108.

\bibitem{E79}
P.~Erd\H{o}s.
\href{https://www.renyi.hu/~p_erdos/1979-17.pdf#page=6}{Problems
and results in graph theory and combinatorial analysis}. In
\emph{Graph Theory and Related Topics}, 1979, 153--163.

\bibitem{FC}
The Formal Conjectures Authors. \emph{Formal Conjectures},
\href{https://github.com/google-deepmind/formal-conjectures/blob/ecc6eb8fff91580c0a16ad135adae1d1323b2c35/FormalConjectures/ErdosProblems/657.lean#L44-L55}{Erd\H{o}s
problem 657}. Lean statement at revision \texttt{ecc6eb8fff91},
accessed 20 December 2026.

\newpage
\bibitem{FPS}
J.~Fox, J.~Pach and A.~Suk.
\href{https://homepages.math.uic.edu/~suk/ddistances080816.pdf}{More
distinct distances under local conditions}. \emph{Combinatorica}
\textbf{38} (2018), 501--509.

\bibitem{GK}
L.~Guth and N.~H.~Katz. On the Erd\H{o}s distinct distances problem
in the plane. \emph{Ann. of Math.} (2) \textbf{181} (2015), 155--190.
\arx{1011.4105v3}.

\bibitem{GKZ}
L.~Guth, N.~H.~Katz and J.~Zahl. On the discretized sum-product
problem. \emph{Int. Math. Res. Not.} \textbf{2021} (2021),
9769--9785. \arx{1804.02475v3}.

\bibitem{KM}
Z.~Kelley and R.~Meka. Strong bounds for 3-progressions.
\arx{2302.05537} (2023, revised 2024).

\bibitem{Koc}
R.~Kocupyr. A complete Lean 4 formalization of an iterative
re-sifting quasi-polynomial bound ($\gamma=1/7$) and
$r_3(N)=o(N/\log N)$ for Erd\H{o}s problem \#142.
\href{https://hexagonmath.org/2612.02580v1}{Hexagon 2612.02580v1}
(2026). \href{https://github.com/RoaminS/erdos142-kelley-meka-lean4/tree/8a4235794616e99183a65fa18779128a1e5c3535}{Source at revision
\texttt{8a4235794616}}.

\bibitem{Korsky}
S.~Korsky. Avoiding isosceles triangles in the integer grid.
\href{https://hexagonmath.org/2611.00922v1}{Hexagon 2611.00922v1}
(2026).

\bibitem{KorskyPower}
S.~Korsky. A power saving for isosceles-free grids.
\href{https://hexagonmath.org/2612.01615v1}{Hexagon 2612.01615v1}
(2026).

\bibitem{Lean}
The Lean developers. \href{https://github.com/leanprover/lean4/releases/tag/v4.36.0-rc2}{\emph{Lean 4.36.0-rc2}}.
Revision \texttt{b35cb10cf2ce}.

\bibitem{Math}
S.~Mathialagan. On bipartite distinct distances in the plane.
\arx{1912.01883} (2019).

\bibitem{Mathlib}
The Mathlib Community. \href{https://github.com/leanprover-community/mathlib4/tree/9d581dfff2e41de989072ea63abf3daf69311520}{\emph{Mathlib}},
Lean mathematics library. Revision \texttt{9d581dfff2e4}.

\bibitem{Nanoda}
The Nanoda contributors.
\href{https://github.com/ammkrn/nanoda_lib/tree/4c544ed4099c8227f07d5de77ad1e69fb0740a27}{\emph{Nanoda}},
proof checker for Lean exports. Revision \texttt{4c544ed4099c}.

\bibitem{PS}
T.~Pham and C.-Y.~Shen. On the distance problem of Erd\H{o}s and Davies.
\arx{2611.40303v1} (2026).

\bibitem{Pinned}
\emph{Pinned distance patterns and macroscopic limits of planar crescent
configurations}. Unpublished manuscript, 24 November 2026.
Bibliographic identification as in \cite[reference 30]{W}.

\bibitem{Sil}
J.~H.~Silverman.
\href{https://swc-math.github.io/aws/2024/2024SilvermanNotes.pdf#page=13}{Canonical
heights on abelian varieties}. Lecture notes, Arizona Winter School,
2024, Section~4.

\bibitem{W}
Y.~Wang. On the eventual nonexistence of planar crescent configurations.
\href{https://hexagonmath.org/2612.02041v1}{Hexagon 2612.02041v1},
14 December 2026.
\end{thebibliography}
\endgroup
\end{document}